\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{booktabs}
\usepackage{float}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newcommand{\SR}{\operatorname{SR}}
\newcommand{\key}{\kappa}
\title[Bounds for the Sidon--Ramsey numbers]{Bounds for the Sidon--Ramsey numbers SR(12) to SR(22)}
\author{Zachary Frazier}
\thanks{Independent Researcher, Seattle, WA, USA. \texttt{zach@zacharyfrazier.org}.
  \emph{ORCID:} \href{https://orcid.org/0009-0007-7212-9769}{\mbox{0009-0007-7212-9769}}}
\subjclass[2020]{Primary 11B13; Secondary 05D10, 05B10, 68R05}
\keywords{Sidon set, Golomb ruler, Sidon--Ramsey number}

\begin{document}

\begin{abstract}
A Sidon set is a set of integers whose positive differences are all distinct. The Sidon--Ramsey number
$\SR(k)$ is the least $n$ such that $\{1,\dots,n\}$ cannot be partitioned into $k$ Sidon sets. We prove the
lower bounds $\SR(13)\ge190$, $\SR(14)\ge219$, $\SR(15)\ge248$, $\SR(16)\ge277$, $\SR(17)\ge302$, $\SR(18)\ge335$,
$\SR(19)\ge362$, $\SR(21)\ge424$ and $\SR(22)\ge465$ by giving explicit partitions. Those for $k\le19$ improve the best earlier bounds, and
for $k=21$ and $22$ we know of no published bounds. We
observe that $\SR(k)\ge k^2$ for all $k\le19$. The partitions were found by a computer search that fixes
several very short Golomb rulers as classes, anneals the next classes and completes the partition
exactly. They are verified in Lean~4. We also show $\SR(12)\le171$ and $\SR(13)\le199$ by exhaustive
searches that choose classes of all sizes in a single order. Together with an earlier partition this gives
$168\le\SR(12)\le171$ and $190\le\SR(13)\le199$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A \emph{Sidon set} is a set of integers whose positive differences are all distinct. Write
$[n]=\{1,\dots,n\}$. A \emph{$k$-split} of $[n]$ is a partition of $[n]$ into at most $k$ Sidon sets, which
we call its \emph{classes}. The \emph{Sidon--Ramsey number} $\SR(k)$ is the least $n$ such that $[n]$ has
no $k$-split. A subset of a Sidon set is again a Sidon set, so a $k$-split of $[n]$ gives one of every
shorter interval. Hence $\SR(k)\ge n+1$ if $[n]$ has a $k$-split, and $\SR(k)\le n$ if it has none.

A Sidon subset of $[n]$ has at most $(1+o(1))\sqrt n$ elements~\cite{ErdosTuran}, so $\SR(k)$ is at most
$(1+o(1))k^2$. Espinosa-Garc\'ia, Montejano, Rold\'an-Pensado and Su\'arez~\cite{EMRS} proved
\[
k^2-O(k^{1.525})\le\SR(k)\le k^2+1.996\,k^{3/2}+O(k),
\]
Agustin~\cite{Agustin} lowered the constant $1.996$ to $\pi/(2\sqrt2)=1.11072\ldots$, and
Majchrzak~\cite{Majchrzak} lowered it slightly further, to $1.110704671$. The exact values for
$k\le7$ are in~\cite{LLXX,EP}, and those for $8\le k\le11$ are in recent
preprints~\cite{Stevens,Yang,First}. For larger $k$ only bounds are known. In this paper we improve
them for $12\le k\le19$ and give lower bounds for $k=21$ and $22$.

\begin{theorem}\label{thm:lower}
$\SR(13)\ge190$, $\SR(14)\ge219$, $\SR(15)\ge248$, $\SR(16)\ge277$, $\SR(17)\ge302$, $\SR(18)\ge335$,
$\SR(19)\ge362$, $\SR(21)\ge424$ and $\SR(22)\ge465$.
\end{theorem}

\begin{theorem}\label{thm:upper}
$\SR(12)\le171$ and $\SR(13)\le199$.
\end{theorem}

Theorem~\ref{thm:lower} is proved by the nine partitions in the appendix. They can be checked by hand,
and we have also verified them in Lean~4. Theorem~\ref{thm:upper} is proved by exhaustive computer
searches. They write no certificate, so the theorem rests on the correctness of our programs. We ran each of the two
searches with two separate programs (Section~\ref{sec:upper}). The partition of $[167]$ into twelve Sidon sets in~\cite{First} gives
$\SR(12)\ge168$, so
\[
168\le\SR(12)\le171\qquad\text{and}\qquad190\le\SR(13)\le199 .
\]

Table~\ref{tab:bounds} compares our bounds with earlier ones. Rold\'an-Pensado, Raggi and
Garibay~\cite{RRG} gave lower and upper bounds for all $k\le20$ in the table. For $k=21$ and $22$ we know of no published
bounds. Since $\SR$ is increasing, $\SR(20)\ge398$ gives only $398$ there as well. The bounds $\SR(13)\ge179$,
$\SR(14)\ge203$ and $\SR(16)\ge254$ have also been announced~\cite{Issue}. The upper bounds of
Agustin~\cite{Agustin} come from counting pairs of points in weighted windows. Those of
Towell~\cite{Towell} come from a computer search and rely on published counts of short Golomb rulers.
None of the works cited in the table has been refereed.

\begin{table}[ht]
\centering
\caption{Bounds for $\SR(k)$, $12\le k\le22$.}
\label{tab:bounds}
\begin{tabular}{rrrrr}
\toprule
& \multicolumn{2}{c}{lower bound} & \multicolumn{2}{c}{upper bound}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
$k$ & earlier & this paper & earlier & this paper\\
\midrule
12 & 168~\cite{First} &  & 182~\cite{Towell} & \textbf{171} \\
13 & 175~\cite{RRG} & \textbf{190} & 213~\cite{Towell} & \textbf{199} \\
14 & 196~\cite{RRG} & \textbf{219} & 245~\cite{Towell} &  \\
15 & 224~\cite{RRG} & \textbf{248} & 276~\cite{Towell} &  \\
16 & 251~\cite{RRG} & \textbf{277} & 321~\cite{RRG} &  \\
17 & 288~\cite{RRG} & \textbf{302} & 376~\cite{Agustin} &  \\
18 & 324~\cite{RRG} & \textbf{335} & 415~\cite{RRG} &  \\
19 & 352~\cite{RRG} & \textbf{362} & 457~\cite{RRG} &  \\
20 & 398~\cite{RRG} &  & 510~\cite{Agustin} &  \\
21 & -- & \textbf{424} & -- & \\
22 & -- & \textbf{465} & -- & \\
\bottomrule
\end{tabular}
\end{table}

We observe that $\SR(k)\ge k^2$ for all $k\le19$.

A heuristic count in~\cite{First} suggests that $\SR(12)=168$, that $\SR(13)$ is $192$ or $193$ and that
$\SR(14)$ is $218$ or $219$. Our bounds agree with this, and they leave only $219$ for $\SR(14)$ if the
heuristic is right.

Section~\ref{sec:method} describes how the partitions were found. Section~\ref{sec:upper} proves
Theorem~\ref{thm:upper}, and Section~\ref{sec:lean} describes the formal verification.

\section{The partitions}\label{sec:method}

A \emph{Golomb ruler} is a Sidon set whose least element is $0$. Its elements are called \emph{marks}, and
its largest element is its \emph{length}. Every Sidon subset of $[n]$ is a translate of a ruler of length at
most $n-1$. The reflection $x\mapsto n+1-x$ maps $[n]$ to itself and Sidon sets to Sidon sets.

\subsection{Short rulers as fixed classes}

A class of a $k$-split of $[n]$ has $n/k$ points on average. The search begins by fixing several disjoint
classes with more points than that, all of them translates of very short rulers. The remaining classes
can then be smaller than average, and small Sidon sets are far more plentiful. For $k=15$, for example, we
fix eight classes that cover $140$ of the $247$ points. The other seven have $107$ points to cover, about
$15.3$ each, while the average over all fifteen classes is about $16.5$. The rulers should be short because
they then lie in the middle part of $[n]$ and leave the points near the ends to the other classes, which have to
be long to reach them.

For $k=13$ we took the short rulers from long lists of rulers with $15$ and $16$ marks. For larger $k$ we used the classical
constructions of Singer~\cite{Singer}, Bose~\cite{Bose} and Ruzsa~\cite{Ruzsa}. Each of these gives
a set of residues modulo some $m$ in which all differences are distinct modulo $m$, and so do its
multiples by units. Short rulers appear as runs of consecutive elements of these sets, in some cases with
a few inner elements left out. Table~\ref{tab:sizes} shows the fixed classes we used.

\begin{table}[ht]
\centering
\caption{The new $k$-splits of $[n]$. The entry $4\times16$ stands for four classes with $16$ points.}
\label{tab:sizes}
\begin{tabular}{rrll}
\toprule
$k$ & $n$ & sizes of the classes & fixed classes\\
\midrule
13 & 189 & $4\times16 + 3\times15 + 2\times14 + 4\times13$ & $4\times16 + 3\times15$ \\
14 & 218 & $2\times18 + 2\times17 + 2\times16 + 4\times15 + 4\times14$ & $2\times18 + 2\times17$ \\
15 & 247 & $4\times18 + 4\times17 + 4\times16 + 2\times15 + 13$ & $4\times18 + 4\times17$ \\
16 & 276 & $2\times19 + 7\times18 + 3\times17 + 2\times16 + 15 + 14$ & $2\times19 + 7\times18$ \\
17 & 301 & $7\times19 + 3\times18 + 4\times17 + 16 + 2\times15$ & $7\times19 + 2\times18$ \\
18 & 334 & $7\times20 + 3\times19 + 5\times18 + 2\times16 + 15$ & $7\times20 + 2\times19$ \\
19 & 361 & $9\times20 + 5\times19 + 2\times18 + 2\times17 + 16$ & $9\times20$ \\
21 & 423 & $10\times22 + 20 + 5\times19 + 4\times18 + 16$ & $10\times22$ \\
22 & 464 & $5\times24 + 4\times23 + 22 + 6\times20 + 3\times19 + 2\times18 + 17$ & $5\times24 + 4\times23 + 22$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Completing the partition}

After the fixed classes come the \emph{middle} classes, all but the last three. Let $R$ be the set of points that
remain once the fixed and middle classes are chosen. The search needs $R$ to have a $3$-split. To judge
this we use a first-moment estimate. Let $E_3$ be the number of three-term arithmetic progressions in $R$
and let $E_4$ be the number of solutions of $a+b=c+d$ with four distinct points of $R$, counted up to order. In a random colouring of $R$ with $q$
colours a given progression has only one colour with probability $q^{-2}$, and a given solution with probability $q^{-3}$. This suggests the score
\[
s(R)=|R|\log q-\lambda\left(\frac{E_4}{q^3}+\frac{E_3}{q^2}\right)
\]
as an estimate for the logarithm of the number of $q$-splits of $R$. The constant $\lambda=1.25$ was chosen by
experiment. We maximise $s(R)$ for $q=3$ by simulated annealing. In one step a middle class is removed and
replaced by a new Sidon set in the free points. Whenever the score is high enough, an exact
backtracking search decides whether $R$ has a $3$-split.

The search is repeated for many choices of the fixed classes and of the random numbers. The
runs that found the partitions for $k=15$ to $18$, $21$ and $22$ took between $89$ and $282$ seconds on one processor
thread. The one for $k=13$ was limited to $15$ minutes on one thread, and it was the only success in $176$ such runs. For $k=19$ the successful run took ten minutes on one thread of a rented
server. It was one of $536$ runs for this $n$, which took $151$ thread hours in all. Starting from short rulers matters a great deal. For $k=15$, annealing
without them needed $28$ minutes on five threads to split $[226]$, and with them we have split
$[247]$. A failed search of this kind proves nothing, so we do not know how close these bounds are to the truth.

\subsection{\texorpdfstring{Mirror-symmetric partitions for $k=14$}{Mirror-symmetric partitions for k=14}}

For $k=14$ we looked only for splits that the reflection maps to themselves. The classes then
come in seven mirror pairs, so only seven classes have to be found. We fix a ruler with $18$ marks and
one with $17$ marks, together with their mirror images. Next we add one $16$-point class and two $15$-point
classes from long lists of rulers, again with their mirror images. For the $16$-point classes we listed all $1{,}488{,}650$ rulers with $16$ marks and length at most $204$, up to
reflection. This leaves four classes. We rank the
remaining sets by a symmetric version of the score, with $q=4$, and try them in this order by an exact
search. Once the lists were ready, the search took five minutes on four threads.

\section{The upper bounds}\label{sec:upper}

We show that $[171]$ has no $12$-split and that $[199]$ has no $13$-split. The idea, due to Stevens~\cite{Stevens}, is to give each point a cost and
to choose the classes in increasing order of cost. We extend it so that classes of different sizes can be
chosen in one common order.

\subsection{\texorpdfstring{The search for $12$ classes}{The search for 12 classes}}

Let $n\in\{171,172,173,174\}$. The case $n=171$ gives the bound, and the other three serve as checks. The point $x\in[n]$ has the cost $w(x)=u_{j(x)}$ from~\cite{First}, where
\[
j(x)=\left\lfloor\frac{40\min(x-1,n-x)}{\lfloor(n-1)/2\rfloor}+\frac12\right\rfloor
\]
and $u_0,\dots,u_{40}$ are
\begin{center}\small
100, 97, 92, 89, 84, 80, 75, 72, 68, 64, 60, 57, 54, 52, 48, 45, 42, 39, 37, 34, 31,\\
29, 27, 25, 24, 22, 19, 17, 16, 14, 12, 10, 8, 7, 5, 4, 3, 3, 2, 1, 0.
\end{center}
So points near the ends are expensive. The cost $w(S)$ of a set $S$ is the sum of the costs of its points. We
define its \emph{key} as
\[
\key(S)=w(S)+D\,(14-|S|),
\]
where $D=240$ for $n=171$ and $D=230$ otherwise. In a $12$-split of $[n]$, where we allow empty classes, the keys of the classes add up to
\[
K=w([n])+D\,(168-n),
\]
whatever their sizes are. So if we choose the classes in increasing order of key, the next class has at most the
average key of the classes still to come. With $m$ classes to come, this average is $K$ minus the keys
chosen so far, divided by $m$.

The search needs a list $\mathcal L$ of all Sidon subsets of $[n]$ with key at most $L$, where $L=595$ for $n=171$ and $L=570$
otherwise. The shortest Golomb ruler with $16$ marks has length $177$~\cite{Shearer}, so no Sidon subset of $[n]$ has more than
$15$ points. A set with at most $11$ points has key at least $3D>L$. The list therefore
consists of the Sidon sets with $15$, $14$, $13$ and $12$ points whose costs are at most $L+D$, $L$, $L-D$ and $L-2D$. In
fact none of them has $12$ points.

The search goes through $\mathcal L$ in order of key. At each step it tries every set that is disjoint from
the classes chosen so far and whose key is at most the average. By reflection, only one of each pair of mirror-image
sets is needed as the first class. No $12$-split was found, so $\SR(12)\le171$. Table~\ref{tab:search} gives the details.

The list is too short at a node where the average key of the classes to come exceeds $L$. This never happened for $n=173$ and $174$.
For $n=172$ it happened at $160$ nodes with two, three or four classes to come. With four classes to
come, some class has at most the average key. We generated all Sidon subsets of the remaining points with
such a key and tried each of them. With three or two classes to come we decided by backtracking, point by point, whether the remaining
points can be split. For $n=171$ there were $45{,}879$ such nodes, with two to five classes to come. The list of all Sidon sets with key
at most $L+20$ settled $45{,}227$ of them in the way described in Section~\ref{sec:thirteen}. The others left $554$ sets of points
to be split into two, three or four Sidon sets. Two programs decided these cases, one with the keys and one with only the complete list of $15$-mark
rulers of length at most $170$. None has a split.

\begin{table}[ht]
\centering
\caption{The four exhaustive searches for $12$-splits. A node is a choice of a class. The last two columns give the
time in CPU hours for the search and for making the lists. The searches for $n\ge172$ ran on a $16$-core AMD Ryzen~9 9950X. The one for
$n=171$ used the second program, and most of it ran on rented servers with slower processors.}
\label{tab:search}
\begin{tabular}{rrrrrrr}
\toprule
$n$ & $K$ & $\lfloor K/12\rfloor$ & $|\mathcal L|$ & nodes & search & lists\\
\midrule
$174$ & $5{,}250$ & $437$ & $27{,}902{,}782$ & $3{,}233{,}135{,}510$ & $0.09$ & $11$\\
$173$ & $5{,}480$ & $456$ & $15{,}194{,}450$ & $35{,}107{,}507{,}235$ & $0.95$ & $9.5$\\
$172$ & $5{,}636$ & $469$ & $11{,}782{,}348$ & $886{,}520{,}976{,}166$ & $23$ & $8.3$\\
$171$ & $5{,}836$ & $486$ & $28{,}042{,}724$ & $15{,}561{,}715{,}229{,}509$ & $819$ & $5.5$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{\texorpdfstring{The search for $13$ classes}{The search for 13 classes}}\label{sec:thirteen}

Let $n\in\{199,200\}$. The case $n=199$ gives the bound. We had searched $n=200$ first, with other keys. For $13$
classes we use the same formula for $w(x)$, but with other values $u_0,\dots,u_{40}$, chosen for
these intervals:
\begin{center}\small
100, 98, 96, 93, 91, 89, 87, 84, 81, 77, 73, 69, 66, 62, 59, 55, 52, 49, 46, 42, 39,\\
35, 33, 30, 27, 25, 24, 21, 19, 17, 14, 12, 11, 10, 8, 7, 5, 3, 1, 1, 1.
\end{center}
The key is now $\key(S)=w(S)+D\,(M-|S|)$ with $D=250$ and $M=16$ for $n=199$, and $D=240$ and $M=17$ for $n=200$.
No Sidon subset of $[199]$ has more than $16$ points. No Sidon subset of $[200]$ has more than $17$, and only two have $17$:
the shortest Golomb ruler with $17$ marks, of length $199$, and its reflection. The keys of a $13$-split again have a
fixed sum $K$.

The list $\mathcal L$ consists of all Sidon sets with key at most $L$, where $L=945$ for $n=199$ and $L=1155$ for $n=200$. No $13$-split
was found (Table~\ref{tab:thirteen}). This time, however, the average key of the classes still to come exceeded $L$ at many
nodes, with three to seven classes to come. At these open nodes the list is too short, and we treated them separately.

\begin{table}[ht]
\centering
\caption{The two exhaustive searches for $13$-splits. The last column gives the time in CPU hours for the search, without the
lists and the open nodes.}
\label{tab:thirteen}
\begin{tabular}{rrrrrrrr}
\toprule
$n$ & $K$ & $\lfloor K/13\rfloor$ & $L$ & $|\mathcal L|$ & nodes & open nodes & search\\
\midrule
$200$ & $13{,}858$ & $1066$ & $1155$ & $3{,}155{,}580$ & $178{,}138{,}514{,}207$ & $122{,}812$ & $11$\\
$199$ & $11{,}067$ & $851$ & $945$ & $6{,}580{,}814$ & $3{,}969{,}819{,}091{,}207$ & $3{,}348{,}181$ & $134$\\
\bottomrule
\end{tabular}
\end{table}

For the open nodes we made the list of all Sidon sets with key at most $L+20$. It has $23{,}523{,}728$ members for $n=199$ and
$12{,}296{,}500$ for $n=200$. In a completion of an open node, either some class belongs to this list or all keys are
at least $L+21$. We tried every class of the first kind. What is left are $43{,}895$ sets of points for $n=199$, and
$1149$ for $n=200$, that would have to be split into Sidon sets with keys of at least $L+21$. Since the sum of the keys is
known, each key then lies in a short interval. In $11{,}608$ and $443$ of these cases, respectively, we used that some class would need at least
$16$ points: the complete list of $16$-mark rulers of length at most $n-1$ shows that this does not lead to a split. The
other cases with at most three classes left were settled by backtracking. In the remaining ones we generated all
Sidon sets with a key in the short interval that contain a chosen point, and continued with each of them. No case
has a split, so $\SR(13)\le199$.

\subsection{Tests}

We tested the programs in several ways. For $16\le n\le19$ the program for $12$ classes finds the same number of $4$-splits of $[n]$ as a
brute-force count. For $k=7$ it finds seven $7$-splits of $[65]$ up to reflection, and for $k=8$ it finds none of $[83]$, in agreement with $\SR(8)=83$. A second search program, written separately,
gives the same results in all these cases. It also confirms that none of $[174]$, $[173]$ and $[172]$ has a $12$-split, using lists made
by a different program that agree set by set with the first ones. The two list programs share the routine that
enumerates rulers. On small cases, with sets of at most nine points, all list programs agree with a plain
enumeration of all Sidon sets. For $[172]$ the second program left
$157$ nodes where its list was too short. We decided them without costs, using only the complete list of $15$-mark rulers of length at most
$171$.

The searches for $[171]$, $[199]$ and $[200]$ were run with the second program. We repeated the searches for $[171]$ and $[199]$ in full with a
third program, written separately from the other two. It uses the same keys and the same list $\mathcal L$, but another rule for cutting branches.
For $[171]$ it visited $2.5\cdot10^{13}$ nodes in $1173$ CPU hours and found no $12$-split. Its open nodes are the same as those of the first search,
up to reflection. The step that settles most of them with the longer list was done with one program.
The list for $[171]$ was made by both list programs and by a third one, which does not share the routine that enumerates rulers, always with the same sets.

For $[199]$ the third program visited $5.9\cdot10^{12}$ nodes in $224$ CPU hours. It found no $13$-split, and its open nodes are the same as those of the first search, up to
reflection. The list, and the longer one used for the open nodes, were made again by the third list program. The sets are the same. A separate program also treated the open nodes of the second run. It settled all but $28{,}150$ of the
$3{,}338{,}586$ distinct nodes, and these leave exactly the cases, $42{,}993$ up to reflection, that the longer list left in the first run. The
last step, which decides these cases, was done with one program.

For $k=4$ and $16\le n\le19$ the third program agrees with the brute-force count. We also hid the $13$-split from the appendix,
and the splits of five shorter intervals that it contains, among $20{,}000$ other Sidon sets. Both programs find them,
also when the list is too short for the most expensive class, so that the split is completed at an open node. The two programs that decide
the last cases agree with plain backtracking on $680$ random sets of points, about two thirds of which have a split into three or four Sidon sets.

The cost grows quickly as $n$ decreases. The search for $[173]$ took eleven times as long as the one for $[174]$, and the
search for $[172]$ took $24$ times as long as the one for $[173]$. With the second program, the search for $[171]$ had $84$ times as many
nodes as the one for $[172]$. We estimate that this method cannot reach $[168]$, the first interval for which no $12$-split is known.

\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:lower} is verified in Lean~4. For each of the nine partitions, a Lean proof checks from
the definition that the classes are Sidon sets and that they cover $[n]$. The proofs are checked by
the Lean kernel. We also verified in this way the five upper bounds stated by Agustin~\cite[Section~5]{Agustin},
namely $\SR(13)\le228$, $\SR(14)\le262$, $\SR(15)\le298$, $\SR(17)\le376$ and $\SR(20)\le510$.
Theorem~\ref{thm:upper} is not formalised. The programs, the Lean proofs and the partitions are
available at~\cite{Code}. The partitions and the run logs of the searches are archived at~\cite{Data}.

\section*{Use of AI tools}

AI coding agents (Anthropic's Claude and Google's Gemini) helped, under the author's direction, to write
the programs and the Lean proofs, run the computations and draft this paper. Gemini proposed fixing short
rulers as classes and the common order for classes of different sizes. It also wrote the search
program for $k=13$, $15$ to $19$, $21$ and $22$, and proposed one of the pruning rules of the second search program. The author takes full responsibility for the content.

\clearpage
\appendix
\section{Tables of the partitions}\label{app:tables}

\begin{table}[H]
\centering\footnotesize
\caption{A new partition of $[189]$ into 13 Sidon sets, so $\SR(13)\ge190$.}
\label{tab:split13}
\begin{tabular}{l}
\toprule
$1, 6, 39, 54, 57, 64, 65, 99, 111, 130, 139, 143, 160, 166, 180, 182$ \\
$2, 13, 34, 35, 62, 70, 77, 79, 82, 108, 133, 149, 163, 167, 173, 186$ \\
$3, 16, 22, 26, 40, 56, 81, 107, 110, 112, 119, 127, 154, 155, 176, 187$ \\
$7, 9, 23, 29, 46, 50, 59, 78, 90, 124, 125, 132, 135, 150, 183, 188$ \\
$8, 11, 15, 30, 58, 75, 88, 93, 104, 113, 114, 137, 145, 179, 185$ \\
$10, 18, 24, 48, 53, 89, 98, 102, 105, 117, 142, 144, 164, 165, 175$ \\
$12, 17, 19, 52, 60, 69, 80, 83, 96, 122, 134, 152, 156, 171, 181$ \\
$21, 33, 44, 66, 72, 74, 103, 106, 116, 120, 121, 141, 177, 184$ \\
$32, 36, 37, 49, 51, 73, 84, 91, 94, 100, 123, 161, 169, 189$ \\
$4, 20, 41, 43, 63, 68, 92, 118, 128, 159, 162, 170, 174$ \\
$5, 14, 45, 47, 95, 101, 109, 129, 136, 146, 147, 168, 172$ \\
$25, 38, 42, 61, 71, 76, 85, 87, 126, 151, 157, 158, 178$ \\
$27, 28, 31, 55, 67, 86, 97, 115, 131, 138, 140, 148, 153$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[H]
\centering\footnotesize
\caption{A new partition of $[218]$ into 14 Sidon sets, so $\SR(14)\ge219$. Only 7 of the sets are listed. The other 7 are their mirror images under $x\mapsto219-x$.}
\label{tab:split14}
\begin{tabular}{l}
\toprule
$1, 3, 11, 23, 54, 57, 83, 84, 90, 99, 131, 149, 154, 168, 189, 193, 206, 217$ \\
$4, 5, 8, 19, 39, 46, 79, 89, 98, 115, 137, 143, 145, 161, 166, 198, 210$ \\
$17, 28, 49, 50, 77, 85, 92, 94, 97, 123, 148, 164, 178, 182, 188, 201$ \\
$7, 15, 16, 43, 47, 93, 105, 108, 118, 138, 152, 157, 159, 175, 181$ \\
$12, 14, 29, 32, 61, 68, 102, 103, 133, 146, 155, 160, 171, 179, 183$ \\
$6, 22, 52, 72, 78, 80, 109, 113, 132, 156, 177, 194, 195, 209$ \\
$20, 34, 66, 69, 91, 100, 107, 124, 144, 163, 174, 184, 186, 192$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[H]
\centering\footnotesize
\caption{A new partition of $[247]$ into 15 Sidon sets, so $\SR(15)\ge248$.}
\label{tab:split15}
\begin{tabular}{l}
\toprule
$3, 21, 33, 35, 74, 87, 93, 96, 122, 130, 155, 172, 179, 195, 199, 200, 210, 246$ \\
$4, 17, 29, 61, 66, 82, 84, 90, 112, 129, 138, 148, 181, 188, 208, 219, 222, 223$ \\
$11, 25, 34, 71, 77, 81, 99, 101, 102, 135, 140, 152, 184, 197, 213, 224, 232, 239$ \\
$23, 24, 27, 38, 58, 65, 98, 108, 117, 134, 156, 162, 164, 180, 185, 217, 229, 242$ \\
$2, 12, 15, 50, 52, 70, 94, 126, 133, 137, 145, 154, 159, 160, 190, 206, 231$ \\
$8, 20, 22, 42, 51, 67, 75, 88, 105, 111, 115, 116, 167, 186, 193, 225, 228$ \\
$26, 40, 41, 53, 76, 79, 86, 107, 123, 141, 163, 165, 171, 182, 214, 234, 243$ \\
$39, 44, 46, 56, 91, 95, 106, 119, 120, 139, 161, 177, 198, 204, 207, 230, 238$ \\
$5, 16, 47, 59, 63, 72, 132, 146, 166, 168, 173, 183, 212, 218, 236, 244$ \\
$9, 36, 48, 57, 62, 73, 97, 125, 143, 144, 147, 201, 203, 209, 216, 245$ \\
$10, 18, 28, 32, 55, 68, 89, 127, 142, 151, 153, 158, 170, 202, 205, 235$ \\
$19, 30, 31, 37, 69, 78, 104, 114, 118, 169, 174, 194, 196, 211, 227, 240$ \\
$1, 13, 43, 45, 54, 121, 124, 128, 149, 157, 175, 176, 192, 215, 237$ \\
$14, 49, 64, 80, 109, 110, 113, 131, 136, 150, 178, 189, 221, 233, 241$ \\
$6, 7, 60, 83, 85, 92, 100, 103, 187, 191, 220, 226, 247$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[H]
\centering\footnotesize
\caption{A new partition of $[276]$ into 16 Sidon sets, so $\SR(16)\ge277$.}
\label{tab:split16}
\begin{tabular}{l}
\toprule
$2, 13, 40, 65, 77, 86, 100, 116, 142, 145, 178, 185, 186, 233, 235, 239, 252, 257, 267$ \\
$7, 11, 22, 56, 64, 66, 99, 122, 127, 136, 139, 163, 201, 217, 223, 230, 248, 249, 269$ \\
$4, 8, 9, 19, 37, 61, 63, 82, 109, 121, 129, 143, 146, 152, 159, 208, 240, 275$ \\
$5, 24, 53, 55, 85, 94, 120, 128, 141, 153, 177, 199, 204, 205, 215, 219, 222, 259$ \\
$6, 20, 54, 70, 80, 95, 107, 108, 112, 115, 151, 174, 180, 198, 220, 229, 231, 250$ \\
$10, 31, 43, 47, 73, 79, 92, 130, 133, 135, 144, 164, 188, 203, 210, 211, 228, 238$ \\
$30, 38, 42, 57, 60, 62, 88, 101, 117, 126, 162, 168, 169, 179, 202, 216, 251, 272$ \\
$33, 48, 59, 68, 71, 102, 104, 118, 123, 131, 148, 155, 196, 197, 236, 254, 258, 264$ \\
$35, 41, 49, 51, 72, 75, 105, 110, 114, 125, 132, 157, 176, 212, 224, 225, 253, 270$ \\
$14, 16, 28, 78, 81, 97, 106, 119, 149, 167, 182, 206, 226, 255, 261, 262, 266$ \\
$17, 23, 27, 39, 74, 93, 98, 158, 160, 183, 191, 192, 221, 232, 247, 260, 274$ \\
$34, 36, 45, 46, 69, 76, 91, 134, 140, 161, 190, 209, 227, 243, 263, 268, 271$ \\
$15, 25, 26, 29, 52, 84, 138, 150, 156, 181, 189, 194, 234, 241, 256, 276$ \\
$18, 32, 67, 87, 96, 103, 111, 113, 170, 173, 195, 207, 213, 218, 245, 246$ \\
$12, 21, 50, 90, 124, 154, 165, 171, 172, 175, 187, 214, 237, 242, 273$ \\
$1, 3, 44, 58, 83, 89, 137, 147, 166, 184, 193, 200, 244, 265$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[H]
\centering\footnotesize
\caption{A new partition of $[301]$ into 17 Sidon sets, so $\SR(17)\ge302$.}
\label{tab:split17}
\begin{tabular}{l}
\toprule
$1, 34, 56, 72, 73, 98, 102, 121, 142, 152, 155, 179, 187, 215, 230, 271, 277, 289, 291$ \\
$5, 9, 22, 74, 75, 89, 96, 101, 120, 130, 136, 138, 174, 213, 224, 233, 256, 281, 284$ \\
$6, 39, 61, 77, 78, 103, 107, 126, 147, 157, 160, 184, 192, 220, 235, 276, 282, 287, 294$ \\
$7, 54, 79, 83, 86, 129, 131, 140, 148, 164, 170, 182, 237, 238, 252, 265, 275, 296, 301$ \\
$10, 18, 42, 47, 68, 82, 91, 93, 145, 158, 161, 178, 188, 200, 206, 247, 262, 266, 300$ \\
$13, 24, 51, 76, 88, 97, 111, 127, 153, 156, 189, 196, 197, 244, 246, 250, 263, 268, 278$ \\
$19, 29, 37, 46, 53, 58, 105, 119, 125, 165, 167, 168, 190, 203, 218, 222, 248, 259, 292$ \\
$2, 11, 21, 28, 43, 66, 70, 113, 146, 171, 199, 202, 207, 223, 236, 280, 286, 298$ \\
$20, 33, 60, 64, 65, 80, 106, 114, 144, 162, 169, 172, 181, 183, 205, 234, 240, 257$ \\
$38, 40, 48, 52, 55, 84, 85, 108, 134, 139, 150, 159, 177, 198, 211, 217, 239, 274$ \\
$4, 36, 59, 104, 110, 115, 128, 135, 143, 185, 195, 229, 231, 232, 258, 272, 293$ \\
$12, 14, 23, 45, 69, 87, 94, 95, 123, 163, 193, 208, 214, 228, 251, 255, 267$ \\
$17, 25, 27, 57, 81, 118, 132, 166, 173, 191, 204, 226, 243, 249, 254, 269, 270$ \\
$30, 31, 62, 67, 71, 124, 137, 151, 154, 176, 209, 219, 225, 227, 253, 273, 288$ \\
$16, 44, 50, 63, 90, 92, 116, 141, 149, 180, 201, 245, 283, 290, 295, 299$ \\
$3, 8, 15, 35, 99, 100, 117, 133, 175, 186, 212, 216, 241, 264, 279$ \\
$26, 32, 41, 49, 109, 112, 122, 194, 210, 221, 242, 260, 261, 285, 297$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[H]
\centering\footnotesize
\caption{A new partition of $[334]$ into 18 Sidon sets, so $\SR(18)\ge335$.}
\label{tab:split18}
\begin{tabular}{l}
\toprule
$6, 13, 85, 97, 99, 103, 118, 123, 140, 150, 153, 198, 199, 227, 238, 261, 269, 305, 321, 330$ \\
$11, 20, 25, 45, 66, 92, 104, 108, 114, 115, 132, 165, 168, 200, 230, 243, 245, 274, 282, 301$ \\
$21, 36, 48, 52, 58, 72, 106, 117, 146, 159, 178, 185, 203, 206, 208, 241, 249, 258, 324, 325$ \\
$22, 55, 59, 77, 90, 98, 105, 128, 147, 157, 205, 210, 219, 221, 222, 246, 266, 300, 306, 332$ \\
$23, 56, 78, 94, 95, 120, 124, 143, 164, 174, 177, 201, 209, 237, 252, 293, 299, 304, 311, 313$ \\
$33, 67, 71, 86, 127, 133, 145, 155, 172, 175, 188, 240, 242, 251, 265, 286, 291, 315, 322, 323$ \\
$34, 38, 49, 83, 91, 93, 126, 149, 154, 163, 166, 190, 228, 244, 250, 257, 275, 276, 296, 326$ \\
$1, 19, 26, 31, 68, 87, 102, 125, 134, 138, 160, 184, 212, 213, 215, 223, 229, 256, 277$ \\
$2, 10, 39, 41, 54, 84, 116, 119, 152, 169, 170, 176, 180, 192, 218, 239, 259, 264, 273$ \\
$4, 9, 18, 24, 51, 75, 107, 109, 179, 182, 186, 204, 234, 247, 278, 288, 316, 327, 328$ \\
$3, 27, 30, 69, 82, 89, 156, 171, 197, 214, 248, 262, 270, 298, 302, 308, 331, 333$ \\
$7, 14, 44, 65, 113, 121, 122, 135, 187, 189, 225, 268, 272, 284, 287, 307, 312, 318$ \\
$12, 28, 43, 57, 60, 64, 70, 111, 130, 141, 167, 191, 216, 255, 260, 283, 295, 317$ \\
$15, 32, 35, 46, 80, 96, 129, 131, 136, 137, 158, 173, 183, 211, 271, 290, 303, 329$ \\
$42, 47, 53, 61, 63, 76, 112, 139, 151, 194, 195, 232, 235, 263, 267, 289, 309, 334$ \\
$5, 29, 37, 79, 81, 88, 181, 193, 196, 207, 226, 236, 253, 292, 314, 320$ \\
$8, 40, 50, 73, 74, 101, 144, 148, 161, 202, 217, 224, 233, 279, 281, 319$ \\
$16, 17, 62, 100, 110, 142, 162, 220, 231, 254, 280, 285, 294, 297, 310$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[H]
\centering\footnotesize
\caption{A new partition of $[361]$ into 19 Sidon sets, so $\SR(19)\ge362$.}
\label{tab:split19}
\begin{tabular}{l}
\toprule
$11, 31, 35, 72, 75, 114, 126, 144, 169, 182, 204, 214, 215, 231, 262, 267, 281, 288, 290, 296$ \\
$14, 24, 48, 109, 135, 146, 158, 163, 166, 167, 185, 210, 226, 240, 255, 291, 293, 326, 333, 339$ \\
$23, 53, 73, 74, 92, 99, 105, 121, 159, 183, 186, 195, 200, 223, 256, 258, 266, 300, 311, 315$ \\
$27, 39, 40, 71, 79, 81, 97, 100, 117, 124, 147, 172, 206, 228, 234, 239, 243, 308, 322, 357$ \\
$33, 34, 41, 44, 101, 110, 127, 149, 154, 189, 191, 212, 227, 241, 245, 261, 273, 286, 292, 316$ \\
$38, 47, 55, 88, 90, 93, 111, 118, 137, 150, 179, 190, 224, 238, 244, 248, 260, 275, 352, 353$ \\
$43, 51, 60, 82, 83, 157, 160, 173, 193, 207, 211, 217, 222, 252, 259, 278, 280, 305, 348, 360$ \\
$52, 62, 67, 80, 84, 86, 133, 134, 141, 174, 177, 203, 219, 233, 242, 254, 279, 306, 317, 337$ \\
$57, 58, 65, 89, 94, 115, 129, 138, 140, 192, 205, 208, 225, 235, 247, 253, 294, 309, 313, 347$ \\
$1, 13, 36, 70, 123, 130, 131, 136, 178, 194, 209, 237, 274, 276, 314, 325, 328, 346, 350$ \\
$2, 6, 8, 15, 29, 85, 107, 122, 151, 197, 216, 232, 249, 277, 285, 303, 334, 335, 345$ \\
$3, 5, 20, 49, 59, 77, 128, 148, 180, 181, 188, 246, 265, 295, 307, 329, 332, 338, 343$ \\
$4, 7, 16, 30, 54, 95, 103, 113, 120, 156, 175, 220, 250, 287, 298, 302, 318, 331, 358$ \\
$9, 25, 32, 61, 64, 69, 78, 142, 143, 168, 170, 201, 213, 264, 299, 321, 340, 355, 361$ \\
$17, 45, 46, 76, 96, 98, 139, 152, 162, 171, 176, 187, 272, 289, 310, 344, 356, 359$ \\
$21, 22, 50, 63, 106, 108, 116, 132, 165, 184, 196, 230, 257, 297, 301, 304, 319, 336$ \\
$10, 18, 37, 42, 104, 119, 125, 153, 164, 199, 270, 283, 284, 320, 324, 327, 349$ \\
$26, 56, 68, 91, 145, 155, 161, 202, 229, 236, 251, 268, 269, 282, 330, 351, 354$ \\
$12, 19, 28, 66, 87, 102, 112, 198, 218, 221, 263, 271, 312, 323, 341, 342$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[H]
\centering\footnotesize
\caption{A new partition of $[423]$ into 21 Sidon sets, so $\SR(21)\ge424$.}
\label{tab:split21}
\begin{tabular}{l}
\toprule
$2, 35, 41, 42, 44, 71, 79, 139, 144, 159, 187, 200, 211, 245, 266, 270, 292, 323, 341, 355, 405, 417$ \\
$4, 26, 45, 61, 76, 97, 103, 143, 151, 177, 221, 224, 277, 287, 289, 300, 307, 332, 391, 392, 396, 420$ \\
$5, 9, 29, 110, 111, 113, 127, 146, 152, 174, 203, 241, 259, 271, 303, 314, 324, 329, 337, 374, 383, 423$ \\
$6, 22, 37, 58, 64, 104, 112, 138, 182, 185, 199, 238, 248, 250, 261, 268, 293, 352, 353, 357, 381, 390$ \\
$7, 10, 25, 50, 87, 109, 123, 125, 129, 158, 175, 214, 219, 226, 267, 286, 295, 349, 350, 360, 373, 407$ \\
$8, 19, 27, 106, 124, 141, 153, 156, 157, 166, 205, 210, 231, 233, 276, 316, 322, 346, 377, 384, 404, 418$ \\
$12, 15, 38, 77, 98, 105, 115, 145, 164, 189, 209, 240, 244, 246, 262, 298, 325, 354, 359, 367, 368, 400$ \\
$24, 30, 46, 48, 67, 80, 119, 150, 161, 170, 196, 197, 225, 237, 282, 297, 305, 330, 335, 379, 389, 393$ \\
$32, 47, 83, 107, 128, 136, 171, 176, 190, 193, 213, 223, 239, 313, 331, 338, 340, 344, 372, 410, 411, 422$ \\
$56, 57, 65, 70, 99, 126, 162, 178, 180, 184, 215, 235, 260, 279, 309, 319, 326, 347, 386, 397, 409, 412$ \\
$14, 18, 53, 81, 82, 90, 155, 204, 216, 258, 264, 274, 285, 308, 363, 365, 370, 385, 403, 416$ \\
$1, 62, 68, 78, 85, 120, 147, 148, 160, 191, 247, 251, 256, 280, 288, 302, 361, 395, 414$ \\
$13, 28, 74, 84, 91, 132, 133, 172, 206, 208, 217, 229, 272, 299, 364, 378, 382, 402, 408$ \\
$21, 66, 75, 88, 89, 118, 183, 188, 194, 230, 232, 249, 265, 290, 318, 321, 369, 401, 419$ \\
$33, 36, 40, 52, 73, 101, 114, 181, 201, 227, 228, 252, 257, 291, 334, 343, 345, 351, 387$ \\
$34, 55, 92, 94, 102, 117, 163, 168, 169, 195, 212, 275, 294, 306, 310, 328, 339, 348, 398$ \\
$3, 17, 54, 72, 130, 140, 165, 207, 255, 304, 312, 315, 317, 356, 376, 399, 406, 421$ \\
$11, 16, 51, 108, 122, 134, 142, 149, 173, 218, 222, 243, 281, 342, 358, 371, 388, 394$ \\
$31, 43, 93, 95, 96, 116, 121, 192, 198, 202, 236, 253, 296, 320, 327, 336, 366, 415$ \\
$59, 60, 86, 100, 131, 135, 137, 154, 167, 220, 254, 263, 278, 283, 311, 333, 375, 413$ \\
$20, 23, 39, 49, 63, 69, 179, 186, 234, 242, 269, 273, 284, 301, 362, 380$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[H]
\centering\footnotesize
\caption{A new partition of $[464]$ into 22 Sidon sets, so $\SR(22)\ge465$.}
\label{tab:split22}
\begin{tabular}{l}
\toprule
$1, 16, 18, 40, 84, 95, 96, 142, 148, 193, 229, 247, 254, 263, 267, 277, 296, 304, 336, 339, 367, 427, 432, 453$ \\
$2, 58, 64, 65, 99, 118, 130, 158, 160, 175, 197, 207, 245, 265, 278, 281, 289, 364, 369, 390, 415, 419, 433, 442$ \\
$3, 12, 26, 30, 55, 76, 81, 156, 164, 167, 180, 200, 238, 248, 270, 285, 287, 315, 327, 346, 380, 381, 387, 443$ \\
$10, 72, 75, 79, 89, 133, 138, 163, 171, 186, 231, 243, 271, 272, 298, 307, 318, 349, 388, 401, 420, 422, 438, 444$ \\
$21, 48, 59, 61, 69, 73, 78, 123, 129, 151, 166, 192, 195, 227, 250, 266, 286, 333, 351, 375, 382, 428, 461, 462$ \\
$5, 43, 45, 51, 106, 107, 111, 132, 189, 205, 220, 223, 237, 264, 274, 313, 341, 348, 360, 371, 384, 393, 413$ \\
$6, 29, 33, 39, 53, 83, 102, 114, 115, 153, 155, 170, 212, 260, 295, 303, 306, 324, 331, 340, 398, 458, 463$ \\
$25, 66, 68, 91, 98, 124, 135, 187, 196, 206, 214, 218, 242, 282, 299, 320, 359, 373, 374, 379, 408, 421, 424$ \\
$41, 50, 71, 86, 100, 104, 112, 143, 168, 191, 233, 244, 246, 249, 268, 319, 329, 356, 357, 363, 403, 423, 455$ \\
$31, 38, 85, 108, 126, 136, 172, 181, 184, 198, 211, 290, 291, 312, 323, 328, 343, 347, 372, 406, 412, 414$ \\
$4, 70, 74, 82, 97, 119, 122, 128, 154, 209, 222, 256, 273, 335, 342, 378, 402, 431, 441, 452$ \\
$7, 9, 57, 60, 90, 109, 178, 216, 225, 240, 251, 283, 305, 310, 317, 389, 429, 430, 446, 450$ \\
$11, 17, 42, 63, 105, 121, 140, 185, 202, 252, 255, 284, 293, 311, 321, 344, 368, 417, 439, 451$ \\
$14, 20, 27, 92, 113, 159, 162, 228, 236, 253, 275, 279, 316, 332, 350, 377, 400, 405, 435, 459$ \\
$22, 28, 37, 80, 116, 117, 134, 145, 208, 221, 259, 261, 280, 292, 361, 391, 395, 411, 418, 457$ \\
$44, 47, 88, 103, 169, 182, 188, 262, 301, 308, 330, 338, 365, 383, 385, 399, 416, 425, 437, 448$ \\
$15, 34, 49, 52, 157, 165, 177, 179, 203, 230, 234, 239, 269, 297, 314, 337, 386, 407, 436$ \\
$24, 93, 110, 137, 139, 174, 199, 204, 213, 217, 232, 258, 309, 358, 370, 394, 426, 449, 460$ \\
$67, 77, 120, 125, 149, 150, 152, 215, 219, 226, 241, 257, 276, 355, 376, 396, 404, 410, 464$ \\
$8, 13, 35, 46, 87, 146, 147, 176, 201, 210, 294, 326, 352, 362, 366, 397, 447, 454$ \\
$19, 32, 56, 101, 144, 161, 173, 194, 235, 288, 334, 345, 353, 354, 409, 434, 440, 456$ \\
$23, 36, 54, 62, 94, 127, 131, 141, 183, 190, 224, 300, 302, 322, 325, 392, 445$ \\
\bottomrule
\end{tabular}
\end{table}

\end{document}